\documentclass[11pt,a4paper,reqno,oneside]{amsart}
\usepackage[a4paper,left=27mm,right=27mm,top=26mm,bottom=26mm,includeheadfoot,headheight=15pt,headsep=12pt,footskip=17pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage{microtype}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{
  pdftitle={A four-dimensional polynomial counterexample to finite-jet determination of small-time local controllability},
  pdfauthor={Haibo Lu},
  pdfsubject={Geometric control theory}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\cR}{\mathcal R}
\newcommand{\cA}{\mathcal A}
\newcommand{\dif}{\mathrm{d}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}

\title[Finite jets and controllability in dimension four]%
{A four-dimensional polynomial counterexample to finite-jet determination
of small-time local controllability}
\author{Haibo Lu}
\address{Shanghai Institute of Technology}

\begin{document}
\begin{abstract}
We construct a polynomial control-affine system on $\R^4$ that is
small-time locally controllable at the origin with two measurable controls
in $[-1,1]$. Writing $x$ for the first coordinate, we show that adding
$x^{2k}$ to the last equation destroys this property for every integer
$k\ge1$. Thus no finite jet of the fixed system guarantees controllability.
The control driving $x$ also selects between two squares in the last
equation. A slow transition in $\log x$ allows us to reach the negative
fourth axis. For trajectories from zero returning to $x=0$ in time
$\tau\le1/8$, we bound the final height from below by
$-\tfrac23\tau^3 a^2 e^{-1/(2a)}$ when $a=\max|x|>0$. For each $k$ the
integral of $x^{2k}$ dominates this loss uniformly in small time.
For the base system the largest centered reachable ball has radius
$\exp[-(1120/9+o(1))/T^2]$ as $T\downarrow0$.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

How many derivatives of the vector fields at an equilibrium suffice to
guarantee small-time local controllability? Agrachev posed this question
for a finite family of analytic vector fields \cite[question (a)]{Agr}.
In the control-affine formulation of Jafarpour
\cite[Conjecture 1.1]{Jaf}, the order may depend on the entire controllable
system. Jin gave a five-dimensional polynomial counterexample
\cite[Theorem 1]{JinJets}. We give a counterexample in dimension four and
determine the small-time logarithmic asymptotics of its reachable balls.

\subsection{A fixed system and its perturbations}
We consider a tuple $X=(X_0,\ldots,X_m)$ of real analytic vector fields
near $0\in\R^n$, with $X_0(0)=0$. Write $\cR_X(T)$ for the endpoints of
absolutely continuous trajectories satisfying
\[
 \dot p=X_0(p)+\sum_{j=1}^m u_j X_j(p)\quad\text{a.e.},\qquad p(0)=0,
\]
in any duration $0\le\tau\le T$, with Lebesgue measurable controls
$u\in[-1,1]^m$ almost everywhere. The system is \emph{small-time locally
controllable} (STLC) at $0$ if $0\in\operatorname{int}\cR_X(T)$ for every
$T>0$. By inclusion it suffices to check all sufficiently small $T$.
Waiting at the origin with zero input gives the same endpoints in time
exactly $T$. The input bound is fixed as $T$ decreases.

For a given STLC tuple $X$, the finite-jet question asks whether some
integer $N\ge0$ guarantees STLC for every analytic tuple $Y$ of the same
dimensions with the same control set and
\begin{equation}\label{eq:jet}
 D^\alpha Y_j(0)=D^\alpha X_j(0)
 \qquad (0\le j\le m,\ |\alpha|\le N).
\end{equation}
Here $|\alpha|$ is the total order of a state derivative.

In coordinates $(x,y,h,z)$ on $\R^4$, set
\begin{equation}\label{eq:squares}
 q_+=2xh+y,\qquad q_-=2xh+4y,\qquad
 Q_u=\frac{1+u}{2}q_+^2+\frac{1-u}{2}q_-^2.
\end{equation}
Our base system is
\begin{equation}\label{eq:base}
 \dot x=u,\qquad \dot y=h,\qquad \dot h=v,\qquad
 \dot z=Q_u-x^2y^2,\qquad (u,v)\in[-1,1]^2.
\end{equation}
In particular the three polynomial vector fields are
\begin{align*}
 X_0&=\left(0,h,0,\tfrac12(q_+^2+q_-^2)-x^2y^2\right),\\
 X_1&=\left(1,0,0,\tfrac12(q_+^2-q_-^2)\right),\qquad
 X_2=(0,0,1,0).
\end{align*}
For each integer $k\ge1$, let $X^{(k)}$ have the same controlled fields
and drift $X_0+x^{2k}e_z$, where $e_z=(0,0,0,1)$. Its last equation is
\begin{equation}\label{eq:pert}
 \dot z=Q_u-x^2y^2+x^{2k}.
\end{equation}
The obstruction to controllability holds on an entire hyperplane section.

\begin{theorem}\label{thm:jet}
System \eqref{eq:base} is STLC at the origin. For every integer $k\ge1$
there is a $T_k>0$ such that
\begin{equation}\label{eq:section}
 \cR_{X^{(k)}}(T)\cap\{x=0\}\ \subset\ \{z\ge0\}
 \qquad (0<T\le T_k).
\end{equation}
In particular, for every integer $N\ge0$ and every $k$ with $2k>N$,
$Y=X^{(k)}$ satisfies \eqref{eq:jet} and fails to be STLC at the origin.
\end{theorem}

The choice of $X$ thus precedes the choice of $N$. Although $X$ has
degree four, the comparison class has no common degree bound.
The argument leaves dimension three undecided.

For the base system write $\cR(T)=\cR_X(T)$. To compare motion along
the negative $z$-axis with motion in all directions, define
\begin{equation}\label{eq:radii}
 \begin{aligned}
 b(T)&=\sup\{r>0:B(0,r)\subset\cR(T)\},\\
 d(T)&=\sup\{s\ge0:-s e_z\in\cR(T)\},
 \end{aligned}
\end{equation}
where $B$ is an open Euclidean ball. We have $b(T)\le d(T)$, and the
two quantities have the same leading term on a logarithmic scale.

\begin{theorem}\label{thm:rate}
For system \eqref{eq:base},
\begin{equation}\label{eq:rate}
 \lim_{T\downarrow0}T^2\log b(T)
 =\lim_{T\downarrow0}T^2\log d(T)=-\frac{1120}{9}.
\end{equation}
\end{theorem}

\subsection{The logarithmic transition}
On an outward segment $x=t>0$, write $y=x^{-1/2}f(\log x)$.
Since $u=1$, the cost of the square in \eqref{eq:squares} is
\[
 \int q_+^2\dd t=4\int |f'(s)|^2\dd s,\qquad s=\log x.
\]
When $f$ rises from zero to $\beta$ over an interval of length $L$,
Cauchy--Schwarz gives a cost of at least $4\beta^2/L$. A nearly linear
transition comes arbitrarily close to this value. On the way back, $u=-1$ selects a different square,
which vanishes for $y$ proportional to $x^2$. The gain from $x^2y^2$
over both legs is of order $\beta^2 a^2$ for an excursion to $x=a$.
Thus a logarithmic length of order $a^{-2}$ suffices. The bound on
$\ddot y$ then requires a very small amplitude in this construction.
The two legs meet through a short turn at fixed $x$.

To bound negative motion for arbitrary controls with $x(\tau)=0$ we
add the total derivative of $xw(x)y^2$ to $\dot z$. A single logarithmic
weight $w$ works for both extreme velocities. With $a=\max |x|>0$,
the resulting comparison for $\tau\le T\le1/8$ is
\[
 z_{\rm base}(\tau)\ge -\tfrac23 T^3a^2 e^{-1/(2a)},\qquad
 \int_0^\tau x^{2k}\dd t\ge\frac{a^{2k+1}}{2k+1}.
\]
In particular, the integral of $x^{2k}$ dominates the possible loss
for small $T$ at each fixed $k$. Both estimates use the actual peak. Replacing $a$ by $T$ in the first
would lose control of excursions with $a\ll T$. To obtain the constant
in \eqref{eq:rate} we also account for the time available to return
to $x=0$.

\subsection{Relation to earlier results}
Jafarpour's second question \cite[Conjecture 1.2]{Jaf} asks whether STLC
implies $B(0,CT^N)\subset\cR_X(T)$ for some $C>0$, $N\ge1$ and all
sufficiently small $T$. Using closed balls gives the same condition after
decreasing $C$. For two analytic systems on $\R^n$ with a common equilibrium,
the control cube and complete dynamics for piecewise constant inputs,
Jafarpour \cite[Assumption 1 and Theorem 7.1]{Jaf} proves that this ball
condition of order $N$ for $X$ implies the same condition for $Y$ under
\eqref{eq:jet}. Theorem~\ref{thm:rate}
quantifies the failure of the ball condition here. The exclusion
\eqref{eq:section} requires a separate estimate for the perturbed systems.

Jin's construction \cite{JinBall,JinJets} starts from the scalar-input
system studied by Beauchard and Marbach \cite[Proposition 1.21 and \S6]{BM},
\[
 \dot x_1=u,\quad \dot x_2=x_1,\quad \dot x_3=x_2,\quad
 \dot x_4=x_1^2x_3^2-\lambda x_2^4.
\]
They prove that there exists a threshold $\lambda_*$ such that for
$\lambda\le\lambda_*$ every return of the first three coordinates to
zero from the origin gives $x_4\ge0$, even for integrable inputs.
For $\lambda>\lambda_*$ small smooth inputs suffice for STLC. Jin
\cite[Theorem 1 and Lemmas 2--3]{JinBall} used $\lambda=1/9+x_5^2$ with
a separately controlled $\dot x_5=v$. The resulting system is STLC, yet
negative fourth-axis displacements are smaller than every power of time.
Jin then compared the bound in terms of $\max|x_5|$ with the cost of
adding $x_5^{2k}$ to the fourth equation \cite[\S2]{JinJets}.
We use this comparison in dimension four. In \eqref{eq:base} the
coordinate $x$ serves both as the variable of the logarithmic transition
and as the coordinate penalized in \eqref{eq:pert}. Its velocity also
determines the weights of the two squares.

Agrachev \cite[questions (a)--(c)]{Agr} uses finite concatenations of
positive-time flows of a finite family, with total time strictly less
than $T$. Questions (a) and (b) concern jets and power-law inner balls,
respectively. Question (c) asks whether a single bound on the number
of switches suffices for all small $T$. In a four-dimensional scalar-input
example Kawski \cite[Claims 1--2]{Kaw} proved STLC and showed that a fixed
bound on the sign changes of the primitive of the control precludes
small-time motion along the negative fourth axis. This rules out a
uniform switch bound, while the question about jets concerns changes
to the vector fields.

For \eqref{eq:base} take the four fields
\begin{equation}\label{eq:vertices}
 F_{\sigma,\omega}=X_0+\sigma X_1+\omega X_2,\qquad
 \sigma,\omega\in\{-1,1\}.
\end{equation}
Write $\cA(T)$ for the endpoints from zero of these concatenations in
time strictly less than $T$. Here STLC means $0\in\operatorname{int}\cA(T)$
for every $T>0$. All three questions can be tested on this one family.

\begin{corollary}\label{cor:vertices}
The family \eqref{eq:vertices} is STLC, and adding $x^{2k}e_z$ to every
member destroys STLC for each $k\ge1$. The limits in \eqref{eq:rate}
hold with $\cA(T)$ in place of $\cR(T)$ in \eqref{eq:radii}.
No uniform bound on the number of switches suffices to reach a
neighborhood of zero for all small $T$.
\end{corollary}

\noindent\textbf{Organization.}
Section~\ref{sec:construct} constructs reachable balls and gives the lower
estimate in \eqref{eq:rate}. The peak bound in Section~\ref{sec:peak}
completes the proof of Theorem~\ref{thm:jet}. Section~\ref{sec:sharp}
proves the matching upper estimate in \eqref{eq:rate} by treating large
excursions and small oscillations separately. Section~\ref{sec:vertices} proves
Corollary~\ref{cor:vertices} by preserving two moments on each time interval.

\noindent\textbf{Conventions and notation.}
All logarithms are natural. We write $Q$ for $Q_{u(t)}$ along a trajectory.
A loop returns $(x,y,h)$ to zero and may change $z$.
Constants denoted by $C$ may change between estimates and are independent
of the controls and small times unless indicated otherwise.

\section{Loops and a reachable ball}\label{sec:construct}

The first three coordinates can be steered by a single integrator and a
double integrator. To reach a ball we first produce both signs of $z$ at
$(x,y,h)=0$, then compensate for the change in $z$ during the final
steering. We keep track of the size of the negative displacement.

For both systems, successive integration of $u,v,h$ and the last equation
gives a unique absolutely continuous solution from every initial state on
every finite interval. Changing the initial $z$ merely translates the last
coordinate. From the origin,
\begin{equation}\label{eq:basic}
 |x(t)|\le t,\qquad |h(t)|\le t,\qquad |y(t)|\le t^2/2 .
\end{equation}
In particular $|\dot z|\le 16t^4+t^6/4+t^{2k}$ a.e. for the perturbed system,
with the last summand omitted for the base system. Thus all sufficiently
short trajectories stay inside any prescribed state neighborhood of zero.

\subsection{The negative displacement}
On $x>0$, setting the active square to zero on each leg gives
\[
 2x\frac{\dif y}{\dif x}+y=0\quad (u=1),\qquad
 -2x\frac{\dif y}{\dif x}+4y=0\quad (u=-1).
\]
The outward solution $y=\beta x^{-1/2}$ is singular at zero for
$\beta>0$, while the return solution proportional to $x^2$ ends there
with $h=0$. We cut off the outward solution near zero. For a turn at
$x=a$ the two legs then contribute asymptotically $1/2$ and $1/7$ to
the integral of $x^2y^2$ in units of $\beta^2a^2$.

\begin{lemma}\label{lem:loop}
Fix $\ell>56/9$. For all sufficiently small $a>0$ there is an admissible
loop of \eqref{eq:base} of duration $2a+o(a)$ and maximum $x$ equal to $a$
with
\begin{equation}\label{eq:gain}
 \Delta z\le -c_\ell a^7\exp(-5\ell/a^2)
\end{equation}
for a constant $c_\ell>0$ independent of $a$.
\end{lemma}

\begin{proof}
We construct the two legs and match their values of $y$ and $h$ at the turn.

\smallskip
\noindent\textbf{Outward motion.}
Choose a nondecreasing $g\in C^{1,1}([0,1])$ with $g(0)=0$, $g(1)=1$,
$g'(0)=g'(1)=0$ and
\begin{equation}\label{eq:gap}
 \frac4\ell\int_0^1 g'(s)^2\dd s < \frac12+\frac17=\frac9{14}.
\end{equation}
Indeed, for $0<\eta<1/2$ we may take
\[
 g'(s)=\frac{\min\{1,s/\eta,(1-s)/\eta\}}{1-\eta}.
\]
Then $\int_0^1 g'=1$ and
$\int_0^1 (g')^2=(1-4\eta/3)/(1-\eta)^2\to1$ as $\eta\downarrow0$.
The strict inequality
$\ell>56/9$ gives \eqref{eq:gap} for small $\eta$.

Put $L=\ell/a^2$, $b_0=a e^{-L}$ and
\[
 Y(x)=
 \begin{cases}
  0,&0\le x\le b_0,\\
  x^{-1/2}g\bigl(\log(x/b_0)/L\bigr),& b_0<x\le a .
 \end{cases}
\]
The value and first derivative match at $b_0$. On $b_0<x<a$, with
$s=\log(x/b_0)/L$, we have almost everywhere
\begin{align}
 2xY'+Y&=\frac{2g'(s)}{L\sqrt{x}},\label{eq:cancel}\\
 Y''&=x^{-5/2}\left(\tfrac34g(s)-\tfrac2L g'(s)
                           +\tfrac1{L^2}g''(s)\right).\label{eq:accel}
\end{align}
Since $g'$ is Lipschitz, so is $Y'$ on each piece and hence across the
join. By \eqref{eq:accel},
$\|Y''\|_\infty\le C_g b_0^{-5/2}$ once $L\ge1$.
Fix a small $\gamma>0$ with $\gamma C_g\le1$ and set
\begin{equation}\label{eq:beta}
 \beta=\gamma b_0^{5/2}
       =\gamma a^{5/2}\exp(-5\ell/(2a^2)).
\end{equation}
For the stated choice of $g'$, this amplitude is optimal up to a power
of $L$ for the given profile. Indeed, the right limit in
\eqref{eq:accel} at $b_0$ is $b_0^{-5/2}/[\eta(1-\eta)L^2]$, so
$|\beta Y''|\le1$ a.e.\ requires $\beta\le\eta(1-\eta)L^2 b_0^{5/2}$.

For $0\le t\le a$ we take $x=t$, $y=\beta Y(x)$, $h=\beta Y'(x)$.
Then $u=1$ and $v=\beta Y''(x)$ is admissible. We end at
\begin{equation}\label{eq:outend}
 (x,y,h)=\bigl(a,\beta a^{-1/2},-\tfrac12\beta a^{-3/2}\bigr).
\end{equation}
Using \eqref{eq:cancel} and $\dd x/x=L\dd s$ for the square, and $r=x/a$
for the negative term, we obtain
\begin{equation}\label{eq:out}
 \frac{\Delta z_{\rm out}}{\beta^2a^2}
 =\frac4\ell\int_0^1 g'(s)^2\dd s
   -\int_{e^{-L}}^1 r\,g\bigl(1+L^{-1}\log r\bigr)^2\dd r .
\end{equation}
Extending the integrand in the second term of \eqref{eq:out} by zero
to $(0,e^{-L})$, we have pointwise convergence to $r$ on $(0,1]$ and
domination by $r$. Hence this integral tends to $1/2$.

\smallskip
\noindent\textbf{The turn.}
To return along $y=\beta a^{-5/2}x^2$ at speed $\dot x=-1$ we need
$h=-2\beta a^{-3/2}$ at $x=a$. We change $h$ from its value in
\eqref{eq:outend} without a net change in $y$. Put
\[
 p(r)=-\tfrac12+6r-\tfrac{15}{2}r^2,\qquad
 d_a=9\beta a^{-3/2}.
\]
Then $p(0)=-1/2$, $p(1)=-2$, $\int_0^1p=0$, $|p|\le2$ and $|p'|\le9$
on $[0,1]$. In local time $0\le s\le d_a$ take
\[
 u=0,\quad x=a,\quad h=\beta a^{-3/2}p(s/d_a),\quad
 v=p'(s/d_a)/9 .
\]
The zero integral ensures the required final $y$. By \eqref{eq:beta},
$d_a=o(a)$. For $d_a\le a$ we have $|y|\le3\beta a^{-1/2}$ throughout
the turn, so $|q_\pm|\le16\beta a^{-1/2}$. Hence
\begin{equation}\label{eq:turn}
 \Delta z_{\rm turn}\le256\beta^2 a^{-1}d_a
       =2304\beta^3 a^{-5/2}=o(\beta^2a^2).
\end{equation}

\smallskip
\noindent\textbf{Return.}
During the next $a$ units of time let $u=-1$ and
\[
 y=\beta a^{-5/2}x^2,\qquad h=-2\beta a^{-5/2}x,\qquad
 v=2\beta a^{-5/2}.
\]
The initial data agree with the end of the turn, $|v|\le1$ for small
$a$ by \eqref{eq:beta}, and $(x,y,h)$ ends at zero. Since $q_-=0$,
\begin{equation}\label{eq:back}
 \Delta z_{\rm back}=-\beta^2 a^{-5}\int_0^a x^6\dd x
                     =-\tfrac17\beta^2a^2.
\end{equation}
Combining \eqref{eq:out}, \eqref{eq:turn} and \eqref{eq:back}, we have
\[
 \limsup_{a\downarrow0}\frac{\Delta z}{\beta^2a^2}
 \le \frac4\ell\int_0^1 g'(s)^2\dd s-\frac9{14}<0
\]
by \eqref{eq:gap}. Now \eqref{eq:beta} gives \eqref{eq:gain}.
\end{proof}

\subsection{From a vertical interval to a ball}
Only one loop is needed for each target. We reserve a fixed fraction of
the time budget for steering the first three coordinates. The fraction
can be arbitrarily small.

\begin{proposition}\label{prop:lower}
For fixed $0<\varepsilon<1/2$ and $\ell>56/9$, set $a=(1-\varepsilon)T/2$.
For all sufficiently small $T>0$,
\begin{equation}\label{eq:ball}
 B(0,r_T/2)\subset\cR(T),\qquad
 r_T=c_\ell a^7\exp(-5\ell/a^2),
\end{equation}
where $c_\ell$ is as in Lemma~\ref{lem:loop}.
\end{proposition}

\begin{proof}
For a positive displacement of duration $a$ take $x=u=0$ and
$y=t^2(a-t)^2$ with $h=\dot y$, $v=\ddot y$.
This is a loop with $\|v\|_\infty\le2a^2$ and
\[
 \Delta z=\tfrac{17}{2}a^9\int_0^1 r^4(1-r)^4\dd r .
\]
For small $T$ this exceeds $r_T$. On either this loop or that of
Lemma~\ref{lem:loop}, keep $u$ and all durations fixed and multiply $v$
by $\theta\in[0,1]$. Both $y$ and $h$ scale by $\theta$, so $\Delta z$
scales by $\theta^2$. We can therefore reach every $(0,0,0,\zeta)$ with
$|\zeta|\le r_T$ in time at most $2a+d_a$.

Let $\Delta=\varepsilon T/2$. Since $d_a=9\beta a^{-3/2}=o(T)$ we have
$2a+d_a+\Delta\le T$ for small $T$. For the last interval, of length
$\Delta$, let $\xi=(x_*,y_*,h_*)$ be the prescribed horizontal endpoint.
Starting with $(x,y,h)=0$, we take, in the variable $r=t/\Delta$,
\begin{equation}\label{eq:steer}
 x=r x_*,\qquad y=(3r^2-2r^3)y_*+\Delta(r^3-r^2)h_*,
 \qquad h=\dot y .
\end{equation}
The endpoint is $\xi$. For $E=|\xi|\le r_T$ and $\Delta\le1$, differentiation
gives
\[
 \|u\|_\infty\le E/\Delta,\quad \|v\|_\infty\le C E/\Delta^2,\quad
 |x|\le E,\quad |h|\le C E/\Delta,\quad |y|\le C E .
\]
Since $r_T=o(\Delta^2)$, these controls are admissible and $|xh|\le C E$.
Thus the change $H(\xi)$ in $z$ satisfies $|H(\xi)|\le C\Delta E^2$
independently of the starting height. For $|(\xi,z_*)|<r_T/2$ we have
$|z_*-H(\xi)|\le r_T$ for small $T$. The loop with
$\zeta=z_*-H(\xi)$ followed by \eqref{eq:steer} reaches the target exactly.
\end{proof}

The inclusion \eqref{eq:ball} in Proposition~\ref{prop:lower} proves
STLC. Since $T^2\log a\to0$, it also gives
\begin{equation}\label{eq:liminf}
 \liminf_{T\downarrow0} T^2\log b(T)
 \ge -\frac{20\ell}{(1-\varepsilon)^2}.
\end{equation}
The factor $20$ comes from the fifth power of $b_0$ in $\beta^2$ and
the factor four in $T^2/a^2=4/(1-\varepsilon)^2$. Letting
$\ell\downarrow56/9$ and $\varepsilon\downarrow0$ after taking the limit
inferior gives the lower bound $-1120/9$.

\section{An estimate in terms of the peak excursion}\label{sec:peak}

The endpoint condition $x(\tau)=0$ in \eqref{eq:section} is essential.
For instance, $u=-1$ and $v=1$ give
\[
 (x,y,h)=(-t,t^2/2,t),\qquad q_-=0,\qquad
 z(t)=-\frac{t^7}{28}
\]
in the base system. In \eqref{eq:pert} the height increases by
$t^{2k+1}/(2k+1)$ and remains negative for small $t>0$ if $k\ge4$.

On returns to $x=0$ we can integrate a total derivative without a
boundary term. We choose it to control the loss on $|x|\le a$ for
arbitrary reversals of direction. Section~\ref{sec:sharp} will also use
the pointwise estimate on portions of trajectories.

\begin{lemma}\label{lem:rough}
Let $0<a\le1/8$ and define
\begin{equation}\label{eq:rough}
 \delta_a=a e^{-1/(4a)},\quad
 w_a(x)=-\frac1{2+\log^+(|x|/\delta_a)},\quad
 P_a=xw_a(x)y^2,
\end{equation}
where $\log^+ r=\max\{\log r,0\}$ for $r>0$ and $\log^+0=0$.
Along any trajectory of the first three equations of \eqref{eq:base},
almost everywhere on $\{|x|\le a\}$,
\begin{equation}\label{eq:roughdiff}
 Q-x^2y^2+\frac{\dif}{\dif t}P_a(x,y)\ge-2\delta_a^2h^2 .
\end{equation}
\end{lemma}

\begin{proof}
Write $w=w_a(x)$ and $D=xw_a'(x)$, with $D=0$ at $|x|=\delta_a$.
The logarithm is chosen so that $D=w^2$ for $|x|>\delta_a$, whereas
$D=0$ for $|x|\le\delta_a$. For fixed $a$, $w_a$ is Lipschitz and
\begin{equation}\label{eq:chain}
 \dot P_a=u(w+D)y^2+2xwyh\quad\text{a.e.}
\end{equation}
Indeed, an absolutely continuous function has derivative zero almost
everywhere on each level set. The points in a given level set at which the derivative
exists and is nonzero are isolated in the set, hence countable. Thus
$\dot x=0$ almost everywhere on $x=\pm\delta_a$, and the Lipschitz bound
gives the same conclusion for the derivative of $w_a(x(t))$ there.

At a fixed state, $Q_u$ plus the right-hand side of \eqref{eq:chain} is
affine in $u$. Its values at the endpoints of the control interval are
\begin{equation}\label{eq:endpoints}
 \begin{aligned}
 u=1:\quad  &q_+^2+w yq_+ + D y^2,\\
 u=-1:\quad &q_-^2+w yq_- -(5w+D)y^2 .
 \end{aligned}
\end{equation}
These are algebraic evaluations, also at the two cutoff levels where the
actual $u$ is zero almost everywhere. For either square we use
$q^2+w yq\ge q^2/2-w^2y^2/2$.

For $u=1$ and $|x|>\delta_a$ this gives at least $w^2y^2/2$.
In the inner region $|x|\le\delta_a$ we have $w^2=1/4$ and
\[
 \tfrac12q_+^2\ge \tfrac14 y^2-2x^2h^2,
\]
since the difference is $(2xh+y/2)^2$. Hence the first expression in
\eqref{eq:endpoints} is at least $w^2y^2/2-2\delta_a^2h^2$ everywhere.
For $u=-1$ the second expression is at least
$(5|w|-D-w^2/2)y^2\ge w^2y^2/2$ since $D\le w^2$ and $|w|\le1/2$.
The common lower bound holds throughout $[-1,1]$. Finally, for $|x|\le a$,
\[
 |w|\ge\frac1{2+1/(4a)}\ge 2a,\qquad \tfrac12 w^2\ge x^2 .
\]
Subtracting $x^2y^2$ proves \eqref{eq:roughdiff}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:jet}]
STLC of $X$ follows from Proposition~\ref{prop:lower}. Fix any controls
of duration $0<\tau\le1/8$ from zero with $x(\tau)=0$. There are no
terminal conditions on $y,h$. Put $a=\max_{[0,\tau]}|x|\le\tau$.
If $a=0$, then $\dot z=Q\ge0$ a.e.\ in both systems. For $a>0$ the boundary
values of $P_a$ vanish. By Lemma~\ref{lem:rough} and \eqref{eq:basic},
\begin{equation}\label{eq:peak}
 \int_0^\tau (Q-x^2y^2)\dd t
 \ge -2\delta_a^2\int_0^\tau h^2\dd t
 \ge -\tfrac23\tau^3 a^2 e^{-1/(2a)} .
\end{equation}
Since $a\le\tau\le T$, this gives $d(T)\le(2/3)T^5 e^{-1/(2T)}$
for $T\le1/8$. For the perturbation we retain $a$ in \eqref{eq:peak}.

Choose $s_*$ with $|x(s_*)|=a$. Since $x$ is $1$-Lipschitz and starts
at zero, $s_*\ge a$ and $|x(s)|\ge a-(s_*-s)$ on $[s_*-a,s_*]$.
As in the excursion estimate of Jin \cite[\S2]{JinJets}, we obtain
\[
 \int_0^\tau x^{2k}\dd t\ge\int_0^a r^{2k}\dd r
 =\frac{a^{2k+1}}{2k+1}.
\]
For fixed $k\ge1$ the exponential series gives
$e^{-1/(2a)}\le (2k-1)!(2a)^{2k-1}$. Thus for \eqref{eq:pert},
\[
 z(\tau)\ge a^{2k+1}\left(\frac1{2k+1}-C_k\tau^3\right),
 \qquad C_k=\frac{2^{2k}}{3}(2k-1)! .
\]
With $T_k=\min\{1/8,[2(2k+1)C_k]^{-1/3}\}$ the parenthesis is positive
for every $0<\tau\le T_k$, independently of the peak and the controls.
Including duration zero gives \eqref{eq:section}. Every neighborhood
of zero meets the excluded negative axis. Finally the only modified
component differs by $x^{2k}$, whose derivatives through total order $N$
vanish at zero whenever $2k>N$.
\end{proof}

\section{Sharp decay along the negative axis}\label{sec:sharp}

The bound \eqref{eq:peak} is sufficient to compare the two systems,
but its exponential scale differs from that of \eqref{eq:ball}. We now fix a trajectory of \eqref{eq:base} from zero with
$x(\tau)=0$, $0<\tau\le T$, and use
\begin{equation}\label{eq:tent}
 |x(t)|\le\min\{t,\tau-t\}.
\end{equation}
On the positive half-line put $R=\tau-t$. Starting at $x>0$, the largest
level one can visit and still return in time $R$ is $A=(R+x)/2$.
This suggests the function
\begin{equation}\label{eq:V}
 V(x,R)=\int_x^A s\dd s+\frac{A^2}{7}
       =\frac9{14}A^2-\frac{x^2}{2}.
\end{equation}
Indeed, on the ideal outward and return curves where the respective
squares vanish, the integral of $x^2y^2$ from the current point to the
turn at $A$ and back to zero would be $xy^2 V(x,R)$, with $x,y$ evaluated
at the current point. The product $xy^2$ is constant along the ideal outward curve.
This explains the factor $x$ in the next choice of a total derivative.

\subsection{A time-dependent coefficient away from zero}
On $x>0$, \eqref{eq:tent} gives $x\le A\le T/2$, so
$0\le V\le M$ with $M=9T^2/56$. Differentiating \eqref{eq:V} yields
\begin{align}
 x(V_R-V_x)&=x^2,\label{eq:Vplus}\\
 5V+x(V_R+V_x)-x^2
 &=\tfrac9{14}(A-x)(5A+7x)\ge0.\label{eq:Vminus}
\end{align}
These relations account for the negative term in $\dot z$ at the two
extreme velocities. To control the mixed term from differentiating
$y^2$ we add a function $D$ of $x$ alone. For $D\ge0$ we have $|V+D|\le U$, where
$U=M+D$. After reserving $\varepsilon Q$, completing
the square will cost at most $U^2y^2/[4(1-\varepsilon)]$. We therefore
choose $-xD'$ equal to $U^2/[4(1-\varepsilon)]$.

Fix $0<\varepsilon<1/2$. We start with $D(T)=M^2$ and stop at the
level $\delta$ where $U(\delta)=T$. More explicitly, put
\begin{equation}\label{eq:scales}
 c=\frac1{4(1-\varepsilon)},\qquad U_T=M+M^2,\qquad
 \delta=T\exp\left[-\frac1c\left(\frac1{U_T}-\frac1T\right)\right].
\end{equation}
For small $T$, $0<U_T<T$ and $0<\delta<T$. Define on $[\delta,T]$
\begin{equation}\label{eq:U}
 U(x)=\left(\frac1{U_T}-c\log(T/x)\right)^{-1},\qquad
 D(x)=U(x)-M .
\end{equation}
From \eqref{eq:U} we get $U(\delta)=T$, $U(T)=U_T$, $xD'=-cU^2$,
and $M^2\le D\le T$. In particular, for $T\le1$,
\begin{equation}\label{eq:slack}
 2cU^2 \le 4c(D^2+M^2)\le 4D\le 5D .
\end{equation}

We use the coefficient with the remaining time on the positive half-line
and with elapsed time on the negative half-line. For $|x(t)|\ge\delta$ let
\begin{equation}\label{eq:Pone}
 \begin{aligned}
  P_1(t)&=x(t)w(t)y(t)^2,\\
  w(t)&=-V(|x(t)|,R_*)-D(|x(t)|),\qquad
  R_*=\begin{cases}
    \tau-t,&x(t)>0,\\
    t,&x(t)<0.
   \end{cases}
 \end{aligned}
\end{equation}
In either case $|w|\le U(|x|)\le T$. We use the reserved fraction of $Q$ to
control the boundary terms when we integrate over several intervals.

\begin{lemma}\label{lem:outer}
On every interval where $|x|\ge\delta$,
\begin{equation}\label{eq:outer}
 Q-x^2y^2+\dot P_1\ge\varepsilon Q\quad\text{a.e.}
\end{equation}
\end{lemma}

\begin{proof}
For $x\ge\delta$ we have $\dot w=V_R-uV_x+ucU^2/x$. Differentiating
$P_1$ gives $\dot P_1=(uw+x\dot w)y^2+2xwyh$. At the two extreme values
of $u$, the left-hand side of \eqref{eq:outer} is therefore
\begin{align*}
 u=1:\quad &q_+^2+w yq_+ + cU^2 y^2,\\
 u=-1:\quad &q_-^2+w yq_- +
 \bigl(5V+x(V_R+V_x)-x^2+5D-cU^2\bigr)y^2 ,
\end{align*}
where we used \eqref{eq:Vplus} in the first line. By \eqref{eq:Vminus}
and \eqref{eq:slack} the last coefficient in the second line is at least
$cU^2$. For $q=q_\pm$,
\[
 (1-\varepsilon)q^2+w yq+cU^2y^2
 =(1-\varepsilon)\left(q+\frac{wy}{2(1-\varepsilon)}\right)^2
       +c(U^2-w^2)y^2\ge0 .
\]
This proves \eqref{eq:outer} by affinity in $u$.

For $x\le-\delta$, set $t=\tau-s$ and
$(\bar x,\bar y,\bar h)(s)=(-x,y,-h)(t)$.
The transformed controls are $(u,v)(t)$, both squares are unchanged,
and the positive-side expression for $\bar P_1(s)$ equals $-P_1(\tau-s)$.
Its derivative in $s$ is $\dot P_1(\tau-s)$. The transformed $x$ satisfies
\eqref{eq:tent}, and the positive-side calculation used no initial
conditions on $y,h$. This proves the assertion on the negative side.
\end{proof}

\subsection{A short-interval estimate at the cutoff}
The size of a boundary term in \eqref{eq:Pone} is at most $T\delta y^2$
at $|x|=\delta$. The acceleration bound lets us estimate this trace using
$Q$ on just one side of the boundary. The error scales as $\delta^5$, just as the squared
amplitude in \eqref{eq:beta} scales as $b_0^5$.

\begin{lemma}\label{lem:trace}
Suppose $|x(t_0)|=\delta>0$ and $I\subset[0,\tau]$ is an interval of
length $\delta$ with endpoint $t_0$. There is an absolute constant $C_0$
such that
\begin{equation}\label{eq:trace}
 \delta y(t_0)^2+\delta^3h(t_0)^2
 \le C_0\int_I Q\dd t+C_0\delta^5 .
\end{equation}
\end{lemma}

\begin{proof}
Write $t=t_0+e\delta s$ for $0\le s\le1$ and $e\in\{-1,1\}$.
Set $X(s)=x(t)/\delta$, $U_*(s)=u(t)$, $a_1=y(t_0)$ and
$a_2=\delta h(t_0)$. We have $X(0)=\pm1$, $X'=eU_*$, $|X|\le2$ and
\[
 \delta h(t)=a_2+O(\delta^2),\qquad
 y(t)=a_1+e a_2 s+O(\delta^2),
\]
with absolute error bounds since $|\dot h|\le1$. For the affine
approximation to $y$ set
\[
 f_j(s)=2X(s)a_2+j(a_1+e a_2 s),\qquad j=1,4.
\]
We claim that for some $\lambda>0$, uniformly in these data,
\begin{equation}\label{eq:compact}
 \int_0^1\left(\frac{1+U_*}2 f_1^2+\frac{1-U_*}2 f_4^2\right)\dd s
 \ge\lambda(a_1^2+a_2^2).
\end{equation}
By homogeneity assume $a_1^2+a_2^2=1$. We minimize over this unit circle,
the signs $e$ and $X(0)$, and all measurable $|U_*|\le1$ with $X'=eU_*$. Along a minimizing sequence we may fix
the signs and take convergent subsequences of the coefficients. By
Arzel\`a--Ascoli the paths $X$ have a uniformly convergent subsequence.
We may also assume the controls converge weak-star in the unit ball
of $L^\infty(0,1)$ since $L^1(0,1)$ is separable.
Integration against interval indicators preserves $X'=eU_*$ in the limit.
Since the $f_j$ converge uniformly, the integral converges by its affine
dependence on $U_*$.

Thus the minimum is attained. If it were zero, then $a_2\ne0$, since
$a_2=0$ gives $f_1^2=1$ and $f_4^2=16$. For $a_2\ne0$,
the two $f_j$ can vanish simultaneously only where $a_1+e a_2 s=0$,
at most one point. Hence $U_*=\pm1$ almost everywhere. On $\{U_*=1\}$
we have $f_1=0$ almost everywhere, whereas
$f_1'=e a_2(2U_*+1)=3e a_2$ there. On $\{U_*=-1\}$ we have $f_4=0$
almost everywhere, whereas $f_4'=e a_2(2U_*+4)=2e a_2$ there.
By the level-set property used in Lemma~\ref{lem:rough}, both sets would
have measure zero. This contradiction proves \eqref{eq:compact}.

The errors in replacing $q_+,q_-$ by $f_1,f_4$ are $O(\delta^2)$.
Using $(f+r)^2\ge f^2/2-r^2$ and rescaling time gives
$\int_I Q\dd t\ge(\lambda/2)\delta(a_1^2+a_2^2)-C\delta^5$,
which proves \eqref{eq:trace}.
\end{proof}

\subsection{Summing over excursions}
There may be infinitely many crossings of $|x|=\delta$, so an error of
order $\delta^5$ per crossing would give no global bound. We apply
Lemma~\ref{lem:outer} only to excursions reaching a second, much larger
level. Lemma~\ref{lem:rough} covers all the intervening times.

\begin{proof}[Proof of Theorem~\ref{thm:rate}]
Keep $\varepsilon$ fixed in \eqref{eq:scales}. Put $a_0=T^3$ and
$\delta_0=\delta_{a_0}=a_0 e^{-1/(4a_0)}$. By \eqref{eq:scales},
\begin{equation}\label{eq:scale-limit}
 T^2\log\delta\longrightarrow-\frac{224}{9}(1-\varepsilon),
 \qquad T^2\log\delta_0\longrightarrow-\infty .
\end{equation}
In particular $\delta<a_0/2$ for small $T$. Among the connected components
of $\{t:|x(t)|>\delta\}$ select those reaching $|x|\ge a_0$, and denote
their union by $J$. Each selected interval has both endpoints at
$|x|=\delta$ by $x(0)=x(\tau)=0$. Its length is at least
$2(a_0-\delta)>2\delta$. The number of selected intervals is at most
$T/[2(a_0-\delta)]=O(T^{-2})$.

Use $P_1$ on the selected intervals and $P_0=P_{a_0}(x,y)$ from
\eqref{eq:rough} on their complement, where $|x|\le a_0$.
At a selected endpoint $t_i$,
\[
 \log(\delta/\delta_0)=\frac1{4T^3}+O(T^{-2}),\qquad
 |w_{a_0}(\pm\delta)|=O(T^3).
\]
Hence $|P_1-P_0|(t_i)\le 2T\delta y(t_i)^2$ for small $T$.
Take $I_i$ of length $\delta$ from $t_i$ into the selected interval.
The interiors of all $I_i$ are disjoint. Counting both ends of each
interval, even at a shared endpoint, Lemma~\ref{lem:trace} gives
\[
 \sum_i |P_1-P_0|(t_i)
 \le 2TC_0\int_J Q\dd t+C T^{-2}\delta^5 .
\]
Since $P_0$ vanishes at $0,\tau$, integration of \eqref{eq:outer} and
\eqref{eq:roughdiff} on the respective intervals gives
\begin{align*}
 z(\tau)&\ge \varepsilon\int_J Q\dd t
       -2\delta_0^2\int_{[0,\tau]\setminus J}h^2\dd t
       -\sum_i|P_1-P_0|(t_i)\\
 &\ge -C T^{-2}\delta^5-2T^3\delta_0^2
\end{align*}
once $2TC_0\le\varepsilon$. The bound is uniform for all durations
$\tau\le T$ and all controls with $x(\tau)=0$, including paths with
infinitely many reversals. By \eqref{eq:scale-limit},
\[
 \limsup_{T\downarrow0}T^2\log d(T)
 \le -\frac{1120}{9}(1-\varepsilon).
\]
Letting $\varepsilon\downarrow0$ and using $b(T)\le d(T)$ together with
\eqref{eq:liminf} proves \eqref{eq:rate}.
\end{proof}

\section{Finite concatenations of the four fields}\label{sec:vertices}

For analytic control-affine systems with a compact convex input set of
full affine span, the qualitative passage from STLC to piecewise constant
extreme controls follows from Sussmann \cite[Propositions 2.2--2.3]{Sus}.
Here we give a direct argument that preserves the interior of the reachable
set with arbitrarily little extra time. The linear equations for $(x,y,h)$
allow exact matching on a time grid. We recover the last coordinate by
varying the controls continuously between two trajectories.

\begin{proposition}\label{prop:vertex}
For the sets in \eqref{eq:radii} and Corollary~\ref{cor:vertices},
\begin{equation}\label{eq:inclusions}
 \operatorname{int}\cR(S)\subset\cA(T)\subset\cR(T)
 \qquad (0<S<T).
\end{equation}
\end{proposition}

\begin{proof}
Consider a scalar control $f$ on a grid cell of length $l$, with local
time $s\in[0,l]$. Let $p=(1+f)/2$, $m=\int_0^l p\dd s$ and
$\mu=\int_0^l s p(s)\dd s$. Since $0\le p\le1$,
\begin{equation}\label{eq:moments}
 m^2/2\le\mu\le lm-m^2/2 .
\end{equation}
The lower bound in \eqref{eq:moments} follows by integrating
$(s-m)(p(s)-\mathbf1_{[0,m]}(s))\ge0$. Reflection gives the second.
If $m>0$, the interval of length $m$ centered at $\mu/m$ lies in
$[0,l]$. Replacing $p$ by its indicator preserves both moments.
For $m=0$ use the zero function. Thus $f$ can be replaced by a
$\{-1,1\}$-valued control with the same two moments. This replacement is
continuous in $L^1$ as a function of $(m,\mu)$, including at $m=0$
where the length tends to zero.

Divide $[0,S]$ into equal cells of length $l$ and make the replacement
separately for $u$ and $v$. At every grid point the values of $x,h$ agree
with the originals by the zeroth moments. The same holds for $y$ since
its cell increment is $lh_{\rm in}+\int_0^l(l-s)v(s)\dd s$, with
$h_{\rm in}$ the initial value on the cell. Both triples are uniformly
Lipschitz with a bound depending only on $S$, by \eqref{eq:basic}.
Freezing $(x,y,h)$ at the left endpoint of each cell changes either
integral of $\dot z$ over that cell by at most $C_S l^2$, by polynomial
smoothness on the bounded state range. The frozen integrals agree by
affinity in $u$ and equality of its zeroth moments. Hence the total error
in $z(S)$ is at most $2C_S S l$.

If $(\xi,z_*)\in\operatorname{int}\cR(S)$, then
$(\xi,z_*\pm r)\in\cR(S)$ for some $r>0$. Wait at the origin if necessary
so both controls have duration $S$. Their convex interpolants still end
at $\xi$ in the first three coordinates by linearity. Choose a common grid
with $2C_S S l<r$. After replacement, the controls depend continuously on the interpolation
parameter in $L^1$. Integrating the first three equations gives continuous
dependence of $(x,y,h)$ in the uniform norm. Since $\dot z$ is affine
in $u$ with continuous coefficients on the bounded state range, the
final height is continuous as well. The heights at the two ends of the interpolation straddle $z_*$. An intermediate parameter
therefore reaches $(\xi,z_*)$ exactly by finitely many arcs of
\eqref{eq:vertices} in time $S<T$. The second inclusion is immediate.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:vertices}]
By \eqref{eq:inclusions} in Proposition~\ref{prop:vertex}, the inradius for $\cA(T)$ lies between $b(S)$
and $b(T)$, and its negative depth lies between $b(S)$ and $d(T)$.
This proves STLC. With $S=(1-\varepsilon)T$, Theorem~\ref{thm:rate}
and then $\varepsilon\downarrow0$ give both limits. Each perturbed
concatenation uses an admissible control of \eqref{eq:pert}, so
\eqref{eq:section} applies. The jets of all four fields agree through
order $N$ if $2k>N$.

For fixed $T$ there is even a common finite bound on the number of
arcs needed for a neighborhood. If $B(0,\rho)\subset\cR(S)$ with
$S<T$, we may take $r=\rho/2$ in the proof of Proposition~\ref{prop:vertex}
for every target in $B(0,\rho/2)$. One grid then suffices, with at most
five arcs per cell since each control has at most two jumps inside it.

To see why the bound must grow, consider a concatenation of at most $K$ arcs of total length
$\tau>0$ ending at $x=0$. The arcs with $u=1$ have total length $\tau/2$.
On one such arc of length $l\ge\tau/(2K)$, $v=\pm1$ is constant and
$q_+=2xh+y$ is quadratic in local time with leading coefficient $5v/2$.
Since $s^2-s+1/6$ is orthogonal to $1,s$ in $L^2(0,1)$ and has squared
norm $1/180$, rescaling gives
\[
 \int_0^\tau Q\dd t\ge \frac{5}{144}\left(\frac{\tau}{2K}\right)^5,
 \qquad
 \int_0^\tau x^2y^2\dd t\le\frac{\tau^7}{28},
\]
where the second inequality follows from \eqref{eq:basic}. For each fixed $K$, the first
bound exceeds the second for all sufficiently small $\tau>0$.
Thus no such concatenation reaches the negative $z$-axis in small time.
\end{proof}

\section*{Declaration of AI use}
OpenAI GPT-6.3 Astra was used to assist with developing the mathematical
arguments, checking symbolic computations, and drafting and editing the
manuscript. The author takes responsibility for the mathematical claims
and the final content.

\end{document}